\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={A recursive characterization of Rayleigh matrices}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\adj}{adj}
\newcommand{\one}{\mathbf{1}}
\newcommand{\tr}{\mathsf T}
\newcommand{\R}{\mathbb R}
\title{A recursive characterization of Rayleigh matrices}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We give a finite recursive test for the complex matrices $A$ with
positive principal minors for which $\det(A+\diag x)$ satisfies the Rayleigh inequalities
throughout the positive orthant. This answers Question~3.3 of Borcea,
Br\"and\'en and Liggett. In an irreducible block, a partition into
two parts of size at least two with rank-one off-diagonal blocks
is called a cut. At a cut one scalar inequality and two smaller
matrices suffice. Each smaller matrix replaces one side of the cut
by a single coordinate. Without a cut, the
block must be diagonally similar either to a Hermitian matrix or
to a real matrix $H$ for which the nonzero coefficients in each
pair of opposite off-diagonal cofactors of $H+\diag x$ have a common
sign. The key step shows that if a cofactor changes sign in the
positive orthant, a real irreducible Rayleigh matrix without a cut
must be diagonally similar to a symmetric matrix.

A block construction gives two Rayleigh matrices. For a rational
example of order ten, the generating polynomial of the associated
measure fails to be log-concave on the
positive orthant and its homogenization fails to be Lorentzian.
For the example of order thirteen, the conditional probability that a
sampled set contains a fixed coordinate is smaller at size five than
at size four. Whether every Rayleigh matrix gives an ultra-log-concave rank
sequence (Question~3.1) remains open.
\end{abstract}

\section{The characterization}

Suppose we sample a subset of $[n]$ with probability proportional to
the principal minor of a $P$-matrix $A$ on the complementary set. Which
matrices make the inclusion events of distinct indices negatively
correlated even when we give each index an arbitrary positive weight?

For an $n\times n$ complex matrix $A$, write $A[S,T]$ for the submatrix
in rows $S$ and columns $T$, and $A[S]=A[S,S]$. Put $D(x)=\diag(x)$ and
\[
 F_A(x)=\det(A+D(x))=\sum_{S\subseteq[n]}\det A[S^c]\,x^S,
 \qquad G_A(x)=\adj(A+D(x)),
\]
where $x^S=\prod_{i\in S}x_i$ and $\det A[\varnothing]=1$.
A $P$-matrix has strictly positive real principal minors. Following
\cite[Definitions~2.5 and~3.1]{BBL}, a matrix is \emph{Rayleigh} if it
is a $P$-matrix and
\begin{equation}\label{ray}
 (\partial_i F_A)(\partial_j F_A)-F_A\,\partial_i\partial_j F_A\ge0
 \qquad (x\in(0,\infty)^n,\ i\ne j).
\end{equation}
The case $i=j$ is automatic by multiaffinity. The probability measure
$\mu_A(S)=\det A[S^c]/\det(A+I)$ has generating polynomial
$F_A(x)/F_A(\one)$. Under the external field $x>0$, the weight
of $S$ becomes $\mu_A(S)x^S$ before normalization. The inclusion
probabilities of $i$ and of the pair $i,j$ are then
$x_i\partial_i F_A/F_A$ and $x_ix_j\partial_i\partial_j F_A/F_A$.
Thus negative correlation in every such field is exactly \eqref{ray}.

Borcea, Br\"and\'en and Liggett \cite[Theorem~3.3]{BBL} characterize
this property by requiring the principal minors of $A+D(x)$ to
satisfy the Hadamard--Fischer--Kotelyansky inequalities for every
$x\ge0$. Positive definite Hermitian matrices and nonsingular
$M$-matrices both pass this test. Question~3.3 of \cite{BBL} asks for a
description of all Rayleigh matrices. We give a finite test that
eliminates the family of diagonal perturbations.

A matrix is \emph{irreducible} if the directed graph with arcs
$i\to j$ for $A_{ij}\ne0$ is strongly connected. A \emph{cut} is
a partition into two sets of size at least two such that both
off-diagonal blocks have rank at most one. For an irreducible matrix
both ranks at a cut equal one. Diagonal similarities below use
invertible diagonal matrices over $\mathbb C$, and transposes do
not include conjugation.

\begin{theorem}\label{main}
Start with a complex $P$-matrix $A$. The following rules are necessary
and sufficient for $A$ to be Rayleigh.
\begin{enumerate}
\item If $A$ is reducible, every principal block indexed by a strongly
connected component must be Rayleigh.
\item If $A$ is irreducible with a cut, choose any cut and write
\[
 A=\begin{pmatrix}P&uv^\tr\\ wr^\tr&Q\end{pmatrix},
 \qquad p_0=r^\tr P^{-1}u,\qquad q_0=v^\tr Q^{-1}w .
\]
Require $0<p_0q_0<1$ and require both matrices
\begin{equation}\label{children}
 P^+=\begin{pmatrix}P&q_0u\\r^\tr&1\end{pmatrix},
 \qquad Q^+=\begin{pmatrix}Q&p_0w\\v^\tr&1\end{pmatrix}
\end{equation}
to be Rayleigh.
\item If $A$ is irreducible without a cut, require that $A$ be
diagonally similar to at least one of the following matrices.
\begin{enumerate}
\item A Hermitian matrix.
\item A real matrix $H$ such that for each $i\ne j$ all nonzero
coefficients of $(G_H)_{ij}$ and $(G_H)_{ji}$, taken together,
have the same sign. This sign may depend on the pair.
\end{enumerate}
\end{enumerate}
\end{theorem}

The $P$-matrix requirement is understood at every step. The recursion
strictly decreases the order. Even the diagonal similarities in the
last rule can be tested by finitely many comparisons. For reality,
make the entries along a spanning tree of the underlying undirected
graph equal to one, choosing one nonzero orientation per edge.
If any real representative exists, this normalization can be made
from it by a real scaling, and the result is unique. Real diagonal
similarity multiplies opposite cofactors by factors of the same sign.
For the Hermitian test, check for symmetric support and solve
$h_i A_{ij}=h_j\overline{A_{ji}}$ for positive $h_i$ by propagating
ratios along the tree and checking all entries. The required scaling
has diagonal $\sqrt{h_i}$.

Cuts also occur in the study of principal-minor equivalence.
Chatterjee, Ghosh, Gurjar and Raj \cite[Theorem~1.1]{CGGR}
characterize that equivalence for irreducible matrices using cut
transposes. For two matrices with nonzero off-diagonal entries and
a common cut, Aravind et al.\ \cite[Lemma~5.7]{ACGGRS} reduce
equivalence to tests on each side enlarged by one index from the
other side. In \eqref{children} the extra coordinate is chosen to
simulate the full range of diagonal perturbations on the opposite
side. A related question concerning real stability of $F_A$,
Question~3.4 of \cite{BBL}, was answered by Al Ahmadieh
\cite[Corollary~7.3]{AA} using Hermitian representatives of the
irreducible blocks.

\subsection{Rank sequences and conditional probabilities}

Write $r_k=\Pr_{\mu_A}(|S|=k)$ for the probability of rank $k$.
Question~3.1 of \cite{BBL} asks whether the rank sequence of every
Rayleigh matrix is ultra-log-concave, that is, whether
\[
 \frac{r_k}{\binom nk}
 =\frac{1}{\binom nk}\sum_{|S|=k}\mu_A(S),\qquad 0\le k\le n,
\]
is log-concave in $k$. For general Rayleigh measures the answer
is negative \cite[Section~7, Counterexample~1]{BBL}. That example
assigns weight zero to some sets, whereas $\mu_A$ gives positive
weight to every set.

One way to prove ultra-log-concavity would be to show that $\mu_A$
is Lorentzian \cite[Proposition~4.22]{BH}. This means that the
degree-$n$ homogenization of its generating polynomial is Lorentzian
\cite[Definition~4.20]{BH}. The following example rules out this
approach.

\begin{theorem}\label{example}
There is a rational Rayleigh matrix $C$ of order ten for which $F_C$
fails log-concavity on the positive orthant and $\mu_C$ is not
Lorentzian.
\end{theorem}

The same construction gives a different failure in
Proposition~\ref{drop}. For a matrix of order thirteen, a particular
index is less likely to belong to a random five-element set than to
a random four-element set under the corresponding conditional laws.
This compares probabilities \emph{within} ranks. Neither example
settles Question~3.1 about the rank totals.

\section{Inverse entries and cuts}

The inverse of the perturbed matrix serves two purposes. It turns
each Rayleigh inequality into a sign condition on two entries, and
it preserves the ranks of both off-diagonal blocks across any cut.

For $x\ge0$ all principal minors of $A+D(x)$ are positive by expansion
in the diagonal variables. Write $R(x)=(A+D(x))^{-1}$.
Differentiating the determinant and inverse gives
\begin{equation}\label{inverse}
 \partial_i\log F_A=R_{ii},\qquad
 \partial_j R_{ik}=-R_{ij}R_{jk},\qquad
 -\partial_i\partial_j\log F_A=R_{ij}R_{ji}.
\end{equation}
Thus \eqref{ray} requires nonnegative opposite products, also on the
closed orthant by continuity. In particular $R_{ii}>0$ by the
principal cofactor formula. Block triangularization by strongly
connected components factors $F_A$ in disjoint variables, proving
the first rule.

Suppose henceforth that $A$ is irreducible. Each $(G_A)_{ij}$ with
$i\ne j$ is a nonzero polynomial. Indeed, take a shortest path from
$i$ to $j$ and consider the monomial using exactly the diagonal
variables off the path. In the minor deleting row $j$ and column $i$,
a contributing term must contain a path from $i$ to $j$ on the
remaining vertices. It must use every one of them by minimality.
The order is forced by distance from $i$ along a shortest path, so
there is a single nonzero product. Call a positive field \emph{generic}
if every minor of $R$ that is not identically zero is nonzero there.
These fields form a dense open set, since the minors are rational
functions. In particular all entries are nonzero there.

For any bipartition, block inversion preserves both off-diagonal
ranks. Indeed, the upper right block of the inverse is the original
upper right block multiplied on the left by the negative inverse of
the first diagonal block and on the right by an inverse Schur
complement. The lower left block has the analogous formula. It follows
that $R(x)$ and $A$ have exactly the same cuts.

\subsection{Replacing a side of a cut by one coordinate}

Use the notation of the second rule and put
\[
 p(x)=r^\tr(P+D(x))^{-1}u,\qquad
 q(y)=v^\tr(Q+D(y))^{-1}w.
\]
Both functions tend to zero as all their respective arguments tend to
infinity. The Schur complement and the rank-one determinant formula give
\begin{equation}\label{couple}
 F_A(x,y)=F_P(x)F_Q(y)(1-p(x)q(y)).
\end{equation}
In particular $1-pq$ is positive real. Up to the factor $F_Q(y)$,
the first side sees the field $y$ only through the scalar $q(y)$.
This is why one new variable can replace the entire second side.
We must determine the range of the scalar and account for pairs
of indices on opposite sides.

Suppose first that $A$ is Rayleigh. For each $i$ on the first side, $\partial_{x_i}\log F_A$
is nonincreasing in every $y_j$ and tends to
$\partial_{x_i}\log F_P$ as $y=t\one$ tends to infinity. Thus every
$x_i$ derivative of $\log(1-pq)$ is nonnegative. Exchanging sides
gives the same conclusion for the $y_j$ derivatives. Hence $pq$
is nonincreasing in each variable and nonnegative by its limit.
If $pq$ vanished identically, all mixed log derivatives across the
cut would vanish, contradicting \eqref{inverse} at a generic field.
This proves $0<p_0q_0<1$.

Whenever this scalar condition holds, we may assume $p_0,q_0>0$
by replacing $u,v$ with $cu,v/c$, where $c=1/p_0$.
This fixes $P^+$ and changes $Q^+$ by diagonal similarity. Setting
one field to zero shows that $p,q$ are real, and in the present
direction both are nonnegative and nonincreasing. By continuity
$q(t\one)$ attains every value in $(0,q_0]$.

Write $z$ for the extra coordinate in $P^+$. Then
\begin{equation}\label{marker}
 F_{P^+}(x,z)=F_P(x)(1+z-q_0p(x))
             =F_A(x,0)/F_Q(0)+zF_P(x).
\end{equation}
All coefficients are strictly positive, proving the $P$ condition.
For $z\ge0$ take $y$ with $q(y)=q_0/(1+z)$. By \eqref{couple}
and \eqref{marker} the two determinants differ by a positive
factor independent of $x$. This handles all pairs within $x$.
For a pair involving $z$ we have
\begin{equation}\label{markerpair}
 \partial_{x_i}\partial_z\log F_{P^+}
   =\frac{q_0\partial_{x_i}p}{(1+z-q_0p)^2}\le0.
\end{equation}
The proof for $Q^+$ interchanges the two sides.

Conversely, assume the scalar condition and the two smaller tests.
Again normalize $p_0,q_0>0$. Equation~\eqref{markerpair} and its
counterpart show that $p,q$ are nonincreasing and hence nonnegative
by their limits. For fixed $y$ with $q(y)>0$, set $z=q_0/q(y)-1$
and use the same matching of log derivatives. For $q(y)=0$ let
$z\to\infty$ in \eqref{marker} after division by $1+z$.
The limit is $F_P(x)>0$ with convergence of its derivatives, as
required by \eqref{couple}. The other side works identically.
Finally
\[
 \partial_{x_i}\partial_{y_j}\log F_A
    =-\frac{(\partial_{x_i}p)(\partial_{y_j}q)}{(1-pq)^2}\le0.
\]
This proves the second rule.

\section{Irreducible matrices without a cut}

Both alternatives of the third rule suffice. Diagonal similarity
preserves $F_A$, and for a Hermitian matrix the products in
\eqref{inverse} are squared moduli. For the real alternative they
are nonnegative because $R=G_A/F_A$ in the chosen representation.
We prove necessity throughout this section under the assumptions
that $A$ is irreducible, Rayleigh and has no cut.

In orders at least four we use Loewy's theorem to reduce to
Hermitian and real representatives. The difficulty in the real case
is that two opposite entries of the inverse could change sign
together. We show that a simultaneous crossing forces symmetry on
a triangle after diagonal scaling. Any obstruction to extending this
symmetry to the other vertices would produce a cut.

\subsection{Reduction to real entries}

At a generic field put $B=R(x)$. All $B_{ij}B_{ji}$ are strictly
positive. If $n\ge4$, we use the following principal-minor theorem
of Loewy \cite{Loewy} in the form given in \cite[Theorem~4.1(b)]{AA}.
For an irreducible matrix of order at least four over a field, if
there is no cut, every matrix over that field with the same principal
minors is diagonally similar to the given matrix or its transpose.
Apply it over $\mathbb C$ to $A$ and $\overline A$, which have
identical principal minors by reality. As the field $x$ is real,
either $\overline B=\Lambda B\Lambda^{-1}$ or $\overline B=\Lambda B^\tr\Lambda^{-1}$
for some invertible diagonal $\Lambda$.

In the first case every oriented triangle product $B_{ij}B_{jk}B_{ki}$
is real. Make the first row real by diagonal similarity.
The first column is then real by positivity of opposite products.
Triangles through the first vertex force all other entries to be real.
In the second case
$\Lambda_{ii}/\Lambda_{jj}=\overline{B_{ij}}/B_{ji}
=|B_{ij}|^2/(B_{ij}B_{ji})>0$,
so a common scalar makes $\Lambda$ positive. Transposing the relation
gives $B^*=\Lambda^{-1}B\Lambda$. Hence
\[
 (\Lambda^{-1/2}B\Lambda^{1/2})^*
 =\Lambda^{1/2}B^*\Lambda^{-1/2}
 =\Lambda^{-1/2}B\Lambda^{1/2},
\]
which gives a Hermitian representative.

For $n=3$ the two oriented triangle products have real sum by
expanding $\det B=1/F_A(x)$, and their product is positive.
Thus they are real or are complex conjugates. In the real case
the preceding normalization works. In the conjugate case make the
first row and column conjugate by matching the moduli in each
opposite pair with a positive diagonal scaling. Cancelling those
entries in the triangle relation gives $B_{23}=\overline{B_{32}}$
in that scaling. For $n\le2$ the diagonal and the one possible
opposite pair suffice. In all cases $A=B^{-1}-D(x)$ inherits
the same type of representative.

We can therefore assume $A$ is real. If no off-diagonal entry of
$G_A$ takes both signs on the positive orthant, each such polynomial
has all its nonzero coefficients of one sign. Indeed, for a coefficient
of $x^S$, put $x_i=t$ on $S$ and $x_i=t^{-1}$ elsewhere. The chosen
monomial has uniquely largest exponent $|S|$ in $t$.
The signs for opposite entries agree by \eqref{inverse} at a generic
field. It remains to prove that a sign change forces diagonal
similarity to a symmetric matrix.

\subsection{A triangle identity from a sign change}

Join two fields of opposite signs for the chosen cofactor by changing
one coordinate at a time. We may perturb both endpoints slightly so
that the cofactor is nonzero at every intermediate corner. Each
corner condition excludes the zero set of a nonzero polynomial in
the two endpoints. On one segment the sign changes, and the changing
coordinate differs from the two indices of the cofactor since its
variables exclude those indices. Relabel so that $R_{12}$ changes
sign as $x_3$ increases. This occurs between two fixed increments
$0$ and $h_*>0$ from the lower endpoint, and persists on an open
neighborhood of that endpoint.

At a generic point of this neighborhood let $B=R(x)$. An increase
$h\ge0$ in coordinate $k$ changes $B$ by the rank-one inverse formula
\begin{equation}\label{update}
 B'_{ij}=B_{ij}-zB_{ik}B_{kj},\qquad
 z=\frac{h}{1+hB_{kk}}\in[0,1/B_{kk}).
\end{equation}
For $k=3$ the affine expression $B'_{12}$ has a simple zero in the
interior of this interval. At that zero $B'_{21}$ must also vanish,
since otherwise their product becomes negative on one side.
Equating the roots gives
\begin{equation}\label{triangle}
 B_{12}B_{23}B_{31}=B_{21}B_{32}B_{13}.
\end{equation}
The equality holds on a nonempty open set, so it is a rational
identity in $x$. It remains true after any fixed diagonal similarity.

Let $X=\{1,2,3\}$. By \eqref{triangle} we can make $B[X]$ symmetric
by real diagonal similarity. Indeed, match the first row and column
on $X$ by positive scaling and cancel their entries in the identity.
The triangle product is positive since $B_{12}/(B_{13}B_{32})>0$
and opposite products are positive. Hence conjugating by a diagonal matrix with entries $\pm1$
to make $B_{12}$ and $B_{13}$ positive also makes $B_{23}$ positive. Write
\begin{equation}\label{root}
 B_{ij}=p_i p_j\quad(i,j\in X,\ i\ne j),\qquad
 p_i>0,\qquad p_3^2=\frac{B_{13}B_{32}}{B_{12}}>B_{33}.
\end{equation}
Here one takes the indicated positive square root and sets
$p_i=B_{i3}/p_3$ for $i=1,2$. The strict inequality expresses
that the zero occurs at $z=1/p_3^2$ inside the allowed interval.
All scalings will be held fixed during each update. They multiply
minors by nonzero constants and preserve genericity.

\subsection{How proportional columns give a cut}

To obtain a cut we need proportionality on a whole block.
The next lemma lets us test it on just a few rows, provided that
testing the corresponding columns gives the same set of indices.
For a set $Y$ of at least two vertices and a vertex $k\notin Y$,
let $E$ be the set of all $d\notin Y$ for which $B[Y,d]$ is
proportional to $B[Y,k]$. Here a single index in a submatrix denotes
a singleton.

\begin{lemma}\label{extend}
At a generic field, suppose the same set $E$ is obtained by testing
proportionality of $B[d,Y]$ to $B[k,Y]$. If $|E|\ge2$, then
$E,E^c$ is a cut.
\end{lemma}
\begin{proof}
For $d\in E\setminus\{k\}$ write $B[Y,d]=\lambda_d B[Y,k]$.
All two-row minors certifying this dependence vanish identically
as functions of the field by genericity. Given $r\notin E\cup Y$,
choose two rows $I\subseteq Y$ with
$\det(B[I,k],B[I,r])\ne0$. Update coordinate $r$ in
\eqref{update}. The minor in rows $I$ and columns $k,d$ stays zero.
Subtracting $\lambda_d$ times its first column from its second gives
\[
 0=-z(B_{rd}-\lambda_d B_{rk})\det(B[I,k],B[I,r]).
\]
Hence the original proportionality holds on all rows outside $E$.
The transpose argument gives the reverse rank bound.
Both sides have at least two vertices, and cuts of $B$ are cuts of $A$.
\end{proof}

\subsection{The vertices outside the triangle}

For $l\notin X$ set
\[
 a_i=B_{il}/p_i,\qquad b_i=B_{li}/p_i\qquad (i\in X).
\]
We have $a_i b_i>0$. Scaling at $l$ makes the three edges from
$l$ to $X$ symmetric precisely when the vectors $a$ and $b$ are
proportional. To see what constrains these vectors, apply \eqref{triangle} after an update at $l$,
and cancel the common factors from \eqref{root}. Writing $\prod_{\rm cyc}$
for the product over $(1,2),(2,3),(3,1)$ gives
\[
 \prod_{\rm cyc}(1-za_i b_j)=\prod_{\rm cyc}(1-zb_i a_j).
\]
The cubic terms cancel. The difference of the two products is
\[
 -z\det[a,b,\one]+z^2\Big(\prod_i a_i b_i\Big)
   \det[a^{-1},b^{-1},\one],
\]
where the reciprocals are taken coordinatewise. Both determinants
vanish, so the three points $(a_i,b_i)$ are collinear, and the
three points $(1/a_i,1/b_i)$ are collinear as well.

If the $a_i$ are constant, update coordinate $3$. For $i=1,2$ the
entries joining $i$ and $l$ become
\[
 p_i a_3(1-zp_3^2),\qquad p_i(b_i-zp_3^2 b_3).
\]
At the interior zero in \eqref{root} the second must vanish as well,
giving $b_i=b_3$. Transposition handles constant $b_i$. In every
case $a_i=a_j$ if and only if $b_i=b_j$, since a vertical or
horizontal line through two distinct points forces one coordinate
to be constant.

If all three points are distinct and neither coordinate is constant,
write $b_i=\alpha a_i+\beta$ and $1/b_i=\gamma/a_i+\delta$,
with $\alpha\ne0$. The polynomial
$(\alpha t+\beta)(\gamma+\delta t)-t$ has three distinct roots and
degree at most two. Its coefficients give $\delta=\beta=0$, so
$a$ and $b$ are proportional.

Consequently, if $a,b$ are not proportional, two points coincide,
say those indexed by $i,j$. Let $k$ be the third vertex of $X$.
In Lemma~\ref{extend} use $Y=\{i,j\}$ with this $k$. For every
exterior vertex the column test is equality of its two $a$ coordinates
and the row test is equality of its two $b$ coordinates.
The sets therefore agree and contain both $k$ and $l$, contradicting
the absence of a cut. This proves proportionality for every $l$.

The proportionality factors are positive. By diagonal scaling at each
exterior vertex we can now make $B[X,l]=B[l,X]^\tr$ simultaneously.
Suppose two distinct exterior vertices $l,r$ satisfy $B_{lr}\ne B_{rl}$.
Update $r$ by a sufficiently small positive amount. The triangle
stays symmetric, its edges stay positive, and the strict inequality
in \eqref{root} persists. The field stays generic by openness.
Thus the argument just given applies again, and with
$u=B[X,l]$, $v=B[X,r]$ the two vectors
\[
 u-zB_{rl}v,\qquad u-zB_{lr}v
\]
must be proportional. Their coefficient determinant in $u,v$ is
nonzero, forcing $u,v$ to be dependent. Use Lemma~\ref{extend}
at the original field with $Y=X$ and $k=l$. The column and row
tests agree by the simultaneous scaling, and both $l$ and $r$ lie
in $E$. This again gives a cut.

We conclude that $B$ is symmetric in the chosen scaling. Inverting
and subtracting the diagonal field proves the Hermitian alternative
for $A$, completing the proof of Theorem~\ref{main}.

\section{A Rayleigh matrix with a non-Lorentzian measure}

For a matrix $A$ of order $N$ put
\[
 Q_A(t,z)=\det(tI_N+D(z)A)
     =\sum_{S\subseteq[N]}\det A[S]\,t^{N-|S|}z^S .
\]
Br\"and\'en and Huh \cite[Theorem~4.15]{BH} prove that $Q_A$ is
Lorentzian for every $M$-matrix. We will show that this conclusion
fails for Rayleigh matrices, even with all principal minors positive.

On specializing $z=s\one$, the coefficient of $t^k s^{N-k}$
in $Q_A$ is $\det(A+I)\sum_{|S|=k}\mu_A(S)$.
Thus identifying the variables retains the rank totals but discards
the behavior in directions perpendicular to $\one$. In one such
direction a single quadratic form will rule out both properties in
Theorem~\ref{example}.

We first relate the two conventions for indexing minors.
Given any Rayleigh matrix $A$, put $C=A^{-1}$. For $z>0$,
with $z^{-1}$ denoting coordinatewise inversion,
\begin{equation}\label{dual}
 F_C(z)=\frac{Q_A(1,z)}{\det A}
       =\frac{\prod_i z_i}{\det A}\, F_A(z^{-1}).
\end{equation}
The first equality gives strictly positive coefficients, so $C$ is a
$P$-matrix. For distinct $i,j$ the mixed log derivative of $F_C$
equals that of $F_A$ at $z^{-1}$ times $z_i^{-2}z_j^{-2}$, proving
that $C$ is Rayleigh. The homogenized generating polynomial of
$\mu_C$ is exactly $Q_A(t,z)/Q_A(1,\one)$. In particular, the
coefficient of $z^S$ in $F_C(z)$ is proportional to $\det A[S]$.
Passing to the inverse interchanges a subset and its complement
in the weights.

\subsection{Replacing each coordinate by a block}

Let $B=(b_{ij})$ be a real symmetric positive definite matrix of
order $g$ with unit diagonal. Put
\[
 \delta_i=\frac{1}{(B^{-1})_{ii}},\qquad
 \rho_i=1-\delta_i=b_{iT}B[T]^{-1}b_{Ti},
 \qquad T=[g]\setminus\{i\}.
\]
The last formula is the Schur complement identity, with value zero
for empty $T$. Thus $0<\delta_i\le1$. Let $J_m=\one_m\one_m^\tr$
and let $L_m$ have ones on and below the diagonal and zeros above.
Choose positive integers $m_i$ with sum $N$. Define $A$ in blocks by
\begin{equation}\label{block}
 A_{ii}=\delta_i L_{m_i}+\rho_i J_{m_i},\qquad
 A_{ij}=b_{ij}\one_{m_i}\one_{m_j}^\tr\quad(i\ne j).
\end{equation}
In particular all individual diagonal entries of $A$ are one.
Each off-diagonal block is constant. Within block $i$ the
entries on and below the diagonal are one, while those above it
are $\rho_i$. This asymmetry will let us change the quadratic form
in the next subsection while retaining all the Rayleigh inequalities.

\begin{proposition}\label{blockprop}
Every matrix in \eqref{block} is Rayleigh.
\end{proposition}
\begin{proof}
Write $d_{ij}$ for the nonnegative field on the $j$th coordinate
in block $i$ and set
\[
 G_i=\delta_i L_{m_i}+D(d_i),\qquad
 K_i=G_i+\rho_i J_{m_i},\qquad
 p_i=\prod_{j=1}^{m_i}\frac{d_{ij}}{\delta_i+d_{ij}} .
\]
Solving $G_i u=\one$ by forward substitution gives
\[
 1-\delta_i\sum_{k=1}^j u_k
   =\prod_{k=1}^j\frac{d_{ik}}{\delta_i+d_{ik}},
 \qquad t_i=\one^\tr G_i^{-1}\one=(1-p_i)/\delta_i .
\]
The determinant and inverse formulas for rank-one updates give
\[
 \det K_i=\det G_i(1+\rho_i t_i)>0,\qquad
 \psi_i=\one^\tr K_i^{-1}\one
       =\frac{t_i}{1+\rho_i t_i}=\frac{1-p_i}{1-\rho_i p_i}.
\]
Hence $0<\psi_i\le1$ and $\psi_i$ is nonincreasing in each field
of its block.

Let $K$ be block diagonal with blocks $K_i$, let $U$ have the block
indicator vectors as columns and let $\Psi=\diag(\psi_i)$.
Then $A+D(d)=K+U(B-I_g)U^\tr$ and $U^\tr K^{-1}U=\Psi$.
Factoring $\det K$ and using $\det(I+XY)=\det(I+YX)$ yields
\begin{equation}\label{factor}
 F_A(d)=\left(\prod_i\det K_i\,\psi_i\right)\det M,\qquad
 M=B+\Psi^{-1}-I_g\succeq B\succ0 .
\end{equation}
At zero field $\psi_i=1$ and $\det K_i=\delta_i^{m_i-1}$.
Any principal submatrix has the same block formulas on its nonempty
blocks, with the original parameters $\delta_i,\rho_i$ and shorter
lengths $\ell_i$. Since the factorization only used
$\delta_i+\rho_i=1$ and $0<\delta_i\le1$ for these parameters,
the corresponding minor equals
$\det B[S]\prod_{i\in S}\delta_i^{\ell_i-1}>0$, where $S$ indexes
the nonempty blocks.

Each $\psi_i^{-1}$ in \eqref{factor} depends only on the field
in block $i$. We can therefore handle a pair in different blocks
by differentiating $\log\det M$. For a pair in a single block we
will instead eliminate all the other blocks at once.

For coordinates $a,b$ in distinct blocks $i,j$, differentiation of
\eqref{factor} gives
\[
 \partial_a\partial_b\log F_A
   =-\big((M^{-1})_{ij}\big)^2
      \partial_a(\psi_i^{-1})\,\partial_b(\psi_j^{-1})\le0.
\]
For a pair inside block $i$, fix the fields outside that block.
Let $H$ be the principal matrix of $A+D(d)$ on the union of the
other blocks, indexed at block level by $T=[g]\setminus\{i\}$.
Write $U_T,K_T$ for the corresponding restrictions.
Then $U_T^\tr H^{-1}U_T=M[T]^{-1}$. Indeed, if $HY=U_T$ and
$V=U_T^\tr Y$, multiplication by $U_T^\tr K_T^{-1}$ gives
$V+\Psi[T](B[T]-I)V=\Psi[T]$. Thus eliminating $H$ gives the
Schur complement
\[
 G_i+(\rho_i-\theta_i)J_{m_i},\qquad
 \theta_i=b_{iT}M[T]^{-1}b_{Ti}.
\]
Since $M[T]\succeq B[T]\succ0$, inverse order gives
$0\le\theta_i\le\rho_i$, also valid with $\theta_i=0$ for empty $T$.
The determinant of the Schur complement is
\[
 \frac{1-\theta_i}{\delta_i}
 \left(\prod_j(\delta_i+d_{ij})\right)(1-\eta_i p_i),
 \qquad \eta_i=\frac{\rho_i-\theta_i}{1-\theta_i}\in[0,1).
\]
Only the last factor contributes to the mixed log derivative within
the block. For distinct $a,b$ it contributes
\[
 -\frac{\eta_i\,\partial_a\partial_b p_i}{1-\eta_i p_i}
 -\frac{\eta_i^2(\partial_a p_i)(\partial_b p_i)}{(1-\eta_i p_i)^2}
 \le0,
\]
since $p_i$ is a product of nonnegative increasing one-variable
functions. This proves the required inequalities on the whole orthant.
\end{proof}

\subsection{The quadratic obstruction}

\begin{proof}[Proof of Theorem~\ref{example}]
For a Rayleigh matrix $A=(a_{ij})$ with unit diagonal set $W=(a_{ij}a_{ji})$,
using individual coordinates. We use the quadratic test in the
proof of \cite[Theorem~4.15, p.~882]{BH}. For clarity, the Hessian
of $\partial_t^{N-2}Q_A/(N-2)!$ is
\[
 \begin{pmatrix}
 N(N-1)&(N-1)\one_N^\tr\\
 (N-1)\one_N&J_N-W
 \end{pmatrix},
\]
as follows from the terms with $|S|\le2$ in $Q_A$.
The Schur complement of the positive leading entry is $J_N/N-W$.
If $Q_A$ is Lorentzian, every quadratic derivative has at most one
positive eigenvalue by \cite[the discussion after Theorem~2.25]{BH}.
Thus necessarily $W-J_N/N\succeq0$. On vectors whose coordinates
sum to zero this tests $W$ itself. By \eqref{inverse}, $-W$ is
also the Hessian of $\log F_{A^{-1}}$ at zero. We therefore seek
a negative direction for $W$ perpendicular to $\one$.

For \eqref{block}, the off-diagonal entries of $W$ are $\rho_i$
within block $i$ and $b_{ij}^2$ between blocks $i,j$.
For $x\in\R^g$ let $\widehat x$ equal $x_i/m_i$ throughout block $i$.
Summing over the blocks gives
\[
 \widehat x^\tr W\widehat x
  =\sum_{i,j} b_{ij}^2 x_i x_j
    -\sum_i \delta_i(1-1/m_i)x_i^2 .
\]
Choose
\[
 B=\begin{pmatrix}1&r&r\\ r&1&s\\ r&s&1\end{pmatrix},
 \qquad r=\frac{3999}{4000},\quad s=\frac{39961}{40000},
 \qquad (m_1,m_2,m_3)=(4,3,3).
\]
Here $1-r^2>0$ and
$\det B=(1-s)(1+s-2r^2)=7761/320000000000>0$, so $B$ is positive
definite. Dividing $\det B$ by the complementary principal minors gives
\[
 (\delta_1,\delta_2,\delta_3)
 =\left(\frac{199}{15992200},\frac{7761}{159980000},
         \frac{7761}{159980000}\right).
\]
Take $x=(-2,1,1)^\tr$. The block values of $\widehat x$ are
$-1/2,1/3,1/3$ and its coordinates sum to zero. Therefore
\begin{align*}
 \widehat x^\tr(W-J_{10}/10)\widehat x
 &=6-8r^2+2s^2-3\delta_1-\tfrac43\delta_2\\
 &=-\frac{313425388281}{511686431200000000}<0 .
\end{align*}
Thus $Q_A$ is not Lorentzian. By Proposition~\ref{blockprop} and
\eqref{dual}, $C=A^{-1}$ is a rational Rayleigh matrix of order ten
with the asserted failure for $\mu_C$.
Moreover, \eqref{inverse} applied to $C$ gives
$\nabla^2\log F_C(0)=-W$, since $C^{-1}=A$.
Its quadratic form is strictly positive on $\widehat x$.
By continuity the same holds at $\varepsilon\one$ for every
sufficiently small $\varepsilon>0$, proving the failure of
log-concavity in the interior.
\end{proof}

\section{A marginal conditioned on the rank}\label{marginal}

For a strongly Rayleigh measure, the conditional probability of any
increasing event is nondecreasing from one rank to the next whenever
both ranks have positive mass \cite[Theorem~4.19]{BBL}.
For general Rayleigh measures even a single inclusion probability
can decrease, as in \cite[Section~7, Counterexample~2]{BBL} and in the
eight-point example of Kahn and Neiman \cite[Proposition~29]{KN}.
Those examples give some subsets weight zero. We show that the same decrease occurs for a measure given by
strictly positive complementary principal minors.

\begin{proposition}\label{drop}
There is a real Rayleigh matrix $M$ of order thirteen such that,
for $S$ drawn from $\mu_M$, a distinguished coordinate $e$ satisfies
\[
 \Pr(e\in S\mid |S|=4)=\frac{3864853714}{4836853069}
 >
 \frac{16882496250}{21394491749}=\Pr(e\in S\mid |S|=5).
\]
\end{proposition}
\begin{proof}
Index the five blocks by $0,1,2,3,4$. Set
\[
 b=\frac{999}{1000},\qquad B=(1-b)I_5+bJ_5,\qquad
 d_i=\frac1{(B^{-1})_{ii}},\qquad D=\diag(\sqrt{d_i}).
\]
Since $0<b<1$, $B$ is positive definite. The matrix $B_0=DB^{-1}D$
is positive definite with unit diagonal, and
$B_0^{-1}=D^{-1}BD^{-1}$ gives $\delta_i=d_i$ for the construction
in \eqref{block}. Apply that construction with base $B_0$ and sizes
$(m_0,\ldots,m_4)=(1,3,3,3,3)$ to obtain $A$. Write $e$ for the
only coordinate of block zero.

Let $L$ be diagonal with value $1/(m_i d_i)$ throughout block $i$,
and set $C=LA$. Proposition~\ref{blockprop} gives the Rayleigh
property of $A$. The identity
$F_C(z)=\det(L)F_A(L^{-1}z)$ shows that $C$ is Rayleigh as well,
since the change of variables and the multiplier are positive.
By \eqref{dual}, $M=C^{-1}$ is Rayleigh and the measure of
\cite{BBL} is $\mu_M(S)=\det C[S]/\det(I+C)$.

To separate the sets of each size into those containing $e$ and
those omitting it, mark the size by $t$ and the presence of $e$
by $u$. Let $F(t,u)=\sum_S \det C[S]\,t^{|S|}u^{\one_{\{e\in S\}}}$.
Write $H_0=1+ut$ and $H_i=(1+t/3)^3$ for $i>0$. For a selection
meeting exactly the blocks in $T$, with $\ell_i$ coordinates
in block $i\in T$, the principal-minor formula in the proof of
Proposition~\ref{blockprop} gives
\[
 \det C[S]=\det B_0[T]\prod_{i\in T}
 \frac{d_i^{\ell_i-1}}{(m_i d_i)^{\ell_i}} .
\]
Summing over nonempty selections in each occupied block and using
$\det B_0[T]=\det(B^{-1}[T])\prod_{i\in T}d_i$ yields
\[
 F(t,u)=\sum_T\det(B^{-1}[T])\prod_{i\in T}(H_i-1)
   =\frac{\det(B+\diag(H_i-1))}{\det B}.
\]
Set $Y=(1+t/3)^3-b$. The numerator is the determinant of
$\diag(1-b+ut,Y,Y,Y,Y)+bJ_5$. Expanding the rank-one update gives
\[
 (\det B)F(t,u)=Y^4+4b(1-b)Y^3+ut(Y^4+4bY^3).
\]
For explicit coefficient extraction put
\[
 c_{j,k}=[t^k]Y^j
  =3^{-k}\sum_{a=0}^j\binom ja(-b)^{j-a}\binom{3a}{k}.
\]
The weights at rank $k$ excluding and including $e$, respectively,
up to a common factor, are
\[
 U_k=c_{4,k}+4b(1-b)c_{3,k},\qquad
 V_k=c_{4,k-1}+4b c_{3,k-1}.
\]
The sum above gives
\[
 \begin{array}{c|rr}
 k& 10^{15}3^k U_k&10^{15}3^k V_k\\ \hline
 4&81647945820000000&324647711976000000\\
 5&324863675928000000&1215539730000000000
 \end{array}
\]
and $V_k/(U_k+V_k)$ gives the stated probabilities.
\end{proof}

The drop compares one inclusion probability at two ranks.
It gives no violation of ultra-log-concavity of the rank sequence.

\section*{Scope of the formalization}
The accompanying Lean~4 sources target the concrete matrix $A$ of
order ten in the proof of Theorem~\ref{example}.
The statement of \texttt{Rayleigh.counterexample} includes unit
diagonal, positivity of all principal minors and of $\det(A+I)$,
positivity and normalization of the weights of $\mu_A$, and the
Rayleigh derivative inequalities for its generating polynomial at
every nonnegative field. It also includes the zero coordinate sum,
exact quadratic value and strict inequality for the witness
$\widehat x$. The recursive characterization, the general block
construction, the passage to $\mu_{A^{-1}}$, the conclusions about
log-concavity and Lorentzian polynomials, and the example of order
thirteen are proved here on paper.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs in this paper,
wrote the manuscript and the Lean code, and conducted the internal
reviews. There has been no independent human verification.

\end{document}